\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[margin=1.03in,top=.86in,bottom=.88in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{HTML}{174B6D}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\usepackage{enumitem}
\hypersetup{pdftitle={Strict upper bounds for the asymptotic rank of odd cycle tensors},pdfauthor={Yan Ru Pei},pdfkeywords={graph tensors, asymptotic tensor rank, odd cycles, asymptotic spectrum, CAT(0) spaces}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\newcommand{\one}{\mathbf 1}

\newcommand{\F}{\mathbb F}
\newcommand{\rank}{\operatorname{R}}
\newcommand{\paperdoi}{\\[2pt]\small\href{https://doi.org/10.5281/zenodo.24523132}{doi:10.5281/zenodo.24523132}}
\setlist{nosep}
\begin{document}
\begin{center}
{\LARGE\bfseries Strict upper bounds for the asymptotic rank\\[3pt] of odd cycle tensors\par}
\vspace{9pt}
{\large Yan Ru Pei}\\[2pt]
Independent researcher\quad$\cdot$\quad\href{https://orcid.org/0000-0002-6999-3691}{ORCID 0000-0002-6999-3691}\\
November 24, 2026\paperdoi
\end{center}
\begin{abstract}
For every field and every odd integer $m\ge5$, the base-two logarithm of the asymptotic rank of the binary $m$-cycle tensor is strictly less than $m^2/(m+1)$, the exact value of Zhou's path-constrained conic relaxation. Equality in the relaxation would force equal distance sums at all sites and a family of tight triangle inequalities. Convexity of distance in the CAT(0) space of spectral wire prices then forces too many sites to coincide. For the five-cycle we obtain the explicit upper bound $25/6-1/200$ by combining the CAT(0) quadrilateral inequality with a variance estimate. Grouping the cycle into three sites and using the exact rectangular matrix multiplication exponent gives a lower bound of $m-1+1/[4(m-2)]$.
\end{abstract}
\section{The exponent and its geometric constraints}
For a graph $G$, put a binary wire $E_{ij}=e_0\otimes e_0+e_1\otimes e_1$ on each edge $ij$ and group all factors incident to the same vertex. Write $T_G$ for the resulting tensor over $\F$, with one tensor leg per vertex. Define
\[
 \Gamma_{\F}(G)=\log_2\widetilde{\rank}_{\F}(T_G),\qquad
 \widetilde{\rank}_{\F}(T)=\lim_{j\to\infty}\rank_{\F}(T^{\otimes j})^{1/j}.
\]
Here $\rank$ is ordinary tensor rank. For $C_m$, replacing each binary wire by one of dimension $n$ gives the multilinear form $\operatorname{tr}(X_1\cdots X_m)$ on $m$ separate $n\times n$ matrices. The exponent measures its rank with all $m$ legs kept separate.
\begin{theorem}\label{main}
For every field $\F$ and every odd $m\ge5$,
\[
 m-1+\frac{1}{4(m-2)}\ \le\ \Gamma_{\F}(C_m)\ <\ \frac{m^2}{m+1}.
\]
For $m=5$, one has $49/12\le\Gamma_{\F}(C_5)<25/6-1/200$.
\end{theorem}
Zhou proved the weak upper inequality and showed that his conic relaxation attains $m^2/(m+1)$ \cite[Theorem 6.6]{zhou}. To see where strictness can enter, fix a normalized spectral point $\phi$ (a monotone, additive and multiplicative tensor invariant). Set $P_{ij}=\log_2\phi(E_{ij})$ for $i\ne j$ and $P_{ii}=0$. Strassen's spectral duality gives the attained maximum
\begin{equation}
 \Gamma_{\F}(G)=\max_{\phi}\sum_{ij\in E(G)}P_{ij}.
 \label{spectral}
\end{equation}
Zhou's quadratic constraint says $Q=J-2P$ is copositive, meaning $u^TQu\ge0$ for all $u\ge0$, where $J$ is the all-ones matrix \cite[Theorem 2.20 and Lemma 5.1]{zhou}. The geometric input is that $P_{ij}=d(x_i,x_j)$ for sites in a CAT(0) space. Sites may coincide. This representation holds over every field \cite[Theorem 4.3]{geometry}. An earlier construction appears in \cite[Appendix C]{claude}.
\newpage
\section{Why an odd cycle cannot attain equality}
Index vertices modulo $m=2k+1$, with $k\ge2$. Write $A=\sum_iP_{i,i+1}$ and let $B$ be the sum over all unordered nonedges. For each $i$ pair its nonneighbors as
\[
 (i+2r,\ i+2r+1),\qquad 1\le r\le k-1.
\]
The two members of each pair are adjacent on the cycle. The triangle inequality bounds their distance by the sum of their distances to $x_i$. Summing over the pairs and over $i$ counts each cycle edge $k-1$ times and each nonedge twice, once from each end. Testing copositivity on $\one$ gives the second inequality below. Consequently
\begin{equation}
 (k-1)A\le2B,\qquad 4(A+B)\le m^2,\qquad A\le m^2/(m+1).
 \label{zhou}
\end{equation}
We use the equality conditions in both inequalities.
\begin{lemma}\label{between}
Let $x_1,\ldots,x_m$ be a finite list in a CAT(0) space such that $H(x_i)=\sum_j d(x_i,x_j)$ is independent of $i$. If $d(x_a,x_b)=d(x_a,x_i)+d(x_i,x_b)$, then $x_i=x_a$ or $x_i=x_b$.
\end{lemma}
\begin{proof}
Suppose $x_i$ lies strictly inside the geodesic from $x_a$ to $x_b$, at parameter $0<t<1$. In a CAT(0) space the distance to each fixed point is convex along the geodesic. For the summand $d(\cdot,x_i)$ the convexity inequality is strict at $t$ because its value is zero and both endpoint values are positive. Summing gives $H(x_i)<(1-t)H(x_a)+tH(x_b)$, a contradiction. Equality in the triangle inequality places $x_i$ on this geodesic by uniqueness.
\end{proof}
\begin{proof}[Proof of strictness in Theorem~\ref{main}]
If equality held in~\eqref{zhou} at an actual spectral point, then $\one^TQ\one=0$. Since $\one$ is in the interior of the nonnegative orthant, the derivative in every coordinate vanishes and $Q\one=0$. Thus $H(x_i)=m/2$ for every $i$. Also every triangle inequality in the counting argument is tight. Lemma~\ref{between} shows that for each of the $k-1$ disjoint pairs associated with $i$, at least one endpoint coincides with $x_i$. Counting $i$ itself, each distinct site has multiplicity at least $k$.

Now $2k+1<3k$, so there are at most two distinct sites. A single site gives $A=0$. With two sites at distance $d>0$ and multiplicities $p,q$, their distance sums are $qd$ and $pd$. Hence $p=q$, contradicting the odd total. The maximum in~\eqref{spectral} is attained, so excluding equality gives strictness for each field.
\end{proof}
\paragraph{The lower bound.}
Assign the first $m-1$ vertices alternately to sites $U,V$, and the last vertex to $W$. Grouping tensor legs preserves simplicity of each rank-one summand and commutes with powers, so it can only lower asymptotic rank. The grouped tensor is rectangular matrix multiplication with edge multiplicities $(m-2,1,1)$. This grouping appears in Christandl and Zuiddam \cite[Remark 3.2]{surgery}. The rectangular exponent at $(a,1,1)$ is $a+1+1/(4a)$ for $a\ge1$ \cite{rect}. The standard rank characterization of the rectangular exponent (see \cite[\S6.1]{zhou}) now gives the left side of Theorem~\ref{main}.
\newpage
\section{A quantitative five-cycle bound}
Relabel the five vertices in pentagram order, with indices modulo five. Put $h_i=d(x_i,x_{i+1})$, $f_i=d(x_i,x_{i+2})$, $B=\sum h_i$, $A=\sum f_i$. Thus $A$ still counts the original cycle edges. Set
\[
 \varepsilon=25/6-A,\quad \delta_i=h_i+h_{i+1}-f_i,\quad
 E=\sum_i\delta_i=2B-A,\quad s=\one^TQ\one=6\varepsilon-2E .
\]
All these quantities are nonnegative. Suppose $\varepsilon\le1/200$. We give incompatible bounds on $V=\sum_i(h_i-B/5)^2$.

\paragraph{Curvature forces variance.}
The CAT(0) quadrilateral inequality bounds the sum of the squared diagonals of four sites by the sum of the squared sides \cite[Eq.~(4.5)]{geometry}. Apply it to each four successive sites in pentagram order. Summing yields $2\sum f_i^2\le3\sum h_i^2+\sum f_i^2$, so
\begin{equation}
 V\ge A^2/15-B^2/5>0.27 .
 \label{lower}
\end{equation}
Here Cauchy--Schwarz gives $\sum f_i^2\ge A^2/5$. We used $A\ge25/6-1/200>4.16$ and $B\le25/4-A<2.1$ from~\eqref{zhou}.

\paragraph{Copositivity limits variance.}
Let $r=Q\one$. For $0<s\le6/200$, the vectors $\one\pm\sqrt{s}\,e_i$ are nonnegative. Testing both in the quadratic form and using $Q_{ii}=1$ gives $|r_i|\le\sqrt{s}$. At $s=0$ the derivative gives $r=0$. Define the cyclic linear operator
\[
 (Lh)_i=h_{i-2}+2h_{i-1}+2h_i+h_{i+1}.
\]
Adding the four distances in row $i$ of $P$ and substituting for $f_i,f_{i-2}$ gives
\[
 (Lh)_i=(5-r_i)/2+\delta_i+\delta_{i-2}.
\]
The Fourier symbol of $L$ is $z^{-2}(1+z)(1+z+z^2)$ at $z^5=1$. Its singular values are $6,(3+\sqrt5)/2,(3-\sqrt5)/2$, the last two each twice. Thus $\|L^{-1}\|_2=(3+\sqrt5)/2<8/3$. Project the row identity orthogonally off the constants. This projection commutes with $L$. The vector $(\delta_i+\delta_{i-2})_i$ is a nonnegative combination of columns of norm $\sqrt2$, with coefficient sum $E$. It follows that
\[
 \sqrt V\le\frac83\left(\frac{\sqrt{5s}}2+\sqrt2 E\right)
 \le\frac83\,\frac{\sqrt{30\varepsilon}}2.
\]
For the last inequality put $x=6\varepsilon\le0.03$. When $x>0$,
$\sqrt{x}-\sqrt{x-2E}\ge E/\sqrt{x}$ and $\sqrt5/(2\sqrt{x})\ge\sqrt2$. When $x=0$ both terms vanish. Hence $V\le (160/3)\varepsilon\le4/15$, contradicting~\eqref{lower}. This excludes $A\ge25/6-1/200$, including the endpoint, and proves the five-cycle claim.
\newpage
\section*{Discussion}
For $C_5$ the resulting interval is $[49/12,2497/600)$. Determining whether the five-leg tensor has a larger exponent than its three-leg grouping remains open in the sources cited here. The strict inequality for general $m$ uses convexity of distance along geodesics and attainment of the spectral maximum. An explicit gap for $m>5$ would require quantitative control of the near-equality configurations.

\paragraph{Provenance.}
OpenAI Codex was used to develop the argument, check the estimates, search the literature and draft the text. The results use the spectral geometry and rectangular exponent theorems cited below.

\end{document}